\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts}
\usepackage[letterpaper,textwidth=6.18in,textheight=9.04in,top=1.01in,headheight=14pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage{xcolor,enumitem,fancyhdr}
\definecolor{ink}{RGB}{22,55,78}
\definecolor{accent}{RGB}{16,86,100}
\usepackage[hyperfootnotes=false,colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,pdftitle={CAT(0) ramification of complex reflection arrangements}]{hyperref}
\newcommand{\C}{\mathbb C}

\newcommand{\cA}{\mathcal A}
\newcommand{\cH}{\mathcal H}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\dd}{\mathrm d}
\newcommand{\grad}{\operatorname{grad}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\Fr}{\operatorname{Re}}
\newcommand{\Area}{\,\dd A}

\newcommand{\ad}{\operatorname{ad}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\parthead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\step}[1]{\par\medskip\noindent\emph{#1.}\enspace}
\newtheoremstyle{main}{8pt}{8pt}{\itshape}{}{\color{ink}\bfseries}{.}{.55em}{}
\theoremstyle{main}
\newtheorem{thm}{Theorem}

\newtheorem{lem}{Lemma}
\newtheorem{prop}[lem]{Proposition}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=1.9em,topsep=4pt,itemsep=1pt,parsep=0pt}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.6ex\@plus-.6ex\@minus-.2ex}{1.35ex\@plus.2ex}{\large\bfseries\color{ink}}}
\makeatother

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} CAT(0) ramification of complex reflection arrangements\par}
\medskip
{\small 17 December 2026}
\end{center}
\begingroup\small\leftskip=1.3em\rightskip=1.3em
\noindent\textbf{Abstract.} We prove that the metric completion of the universal cover of the hyperplane complement of a finite complex reflection group is CAT($0$). This establishes the finite complex reflection group case of Panov and Petrunin’s ramification conjecture and, in particular, Allcock’s conjecture for finite Coxeter groups. By work of Allcock and Charney–Davis, this gives another proof of the $K(\pi,1)$ conjecture for Artin groups.\par\endgroup

\section{Introduction}\label{sec:1}
Let $W$ be a finite group of unitary transformations of a finite-dimensional Hermitian space $V$, generated by complex reflections. A reflection fixes a hyperplane pointwise and acts nontrivially on its normal line. Write $\cA$ for their distinct fixed hyperplanes, called \emph{mirrors}, and set $M=V\smallsetminus\bigcup_{H\in\cA}H$. Call the points of $M$ \emph{regular}. Give the universal cover of $M$ the length metric in which a path has the Euclidean length of its projection. Its metric completion is the \emph{ramification}.
\begin{thm}\label{A}
The ramification of a finite unitary reflection arrangement is $\mathrm{CAT}(0)$.
\end{thm}
Allcock conjectured Theorem~\ref{A} for complexified finite Coxeter groups and raised the case of finite complex reflection groups in a remark following the conjecture \cite[Conjecture 7.1 and Remark (2)]{All}. Panov and Petrunin conjectured the result for all finite complex reflection groups as part of their ramification conjecture \cite[Conjecture 1.1(a)]{PP1}. They also verified their proposed angle condition for these arrangements (see \S\ref{sec:2}).

The proof of Theorem~\ref{A} uses a deformation of the metric. For $0\le s<1$ the model deformation on $\C^*$ is
\[
 |z|^{-2s}|\dd z|^2=\dd r^2+a_s^2r^2\,\dd\theta^2,\qquad a_s=1-s,\quad r=|z|^{a_s}/a_s,\quad\theta=\arg z.
\]
Keeping $r,\theta$ fixed as $s$ varies preserves radial lengths and multiplies angular lengths by $a_s$. In higher dimensions the same two extremes occur, with intermediate behavior in the remaining directions.

The \emph{rank} of $\cA$ is the dimension of the span of the normal lines $H^\perp$. The arrangement is \emph{essential} if these lines span $V$, and \emph{irreducible} if they cannot be partitioned into two nonempty mutually orthogonal families.

By a \emph{cone metric} on $M$ we mean a metric of the form $\dd r^2+r^2g$ in coordinates $(r,x)$, where $x$ is a positive real ray, $g$ is a metric on the space of rays, and $r$ ranges over $(0,\infty)$ on each ray. We call $r$ the \emph{radius} and the level $r=1$ the \emph{unit link}. At $z$ the radial and Hopf directions are the real lines spanned by $z$ and $iz$, respectively. On a rotation-invariant unit link the \emph{horizontal space} is the orthogonal complement of $iz$ in the tangent space of the link.

\begin{thm}[Stretch and collapse]\label{B}
Suppose $\cA$ is essential and irreducible of positive rank. There exist smooth families of flat Hermitian cone metrics $G_s$ on $M$ and diffeomorphisms $\phi_s:M\to M$, $0\le s<1$, with $G_0$ Euclidean and $\phi_0=\mathrm{id}$. Write $r_s$ for the radius of $G_s$. The maps $\phi_s$ commute with scalar rotations and satisfy $r_s\circ\phi_s=r_0$.

For the pullback metrics $Q_s=\phi_s^*G_s$ we have
\begin{equation}\label{eq:1}
 (a_s/a_u)^2 Q_u\le Q_s\le Q_u\qquad(0\le u\le s<1).
\end{equation}
The upper bound is attained in the radial direction and the lower bound in the Hopf direction. On the Euclidean unit link, $\dd\phi_s$ carries the horizontal spaces $\cH$ onto the horizontal spaces of the $G_s$-unit link. For a uniform constant $C$,
\begin{equation}\label{eq:2}
 C^{-1}a_sQ_0|_{\cH}\le Q_s|_{\cH}\le Ca_sQ_0|_{\cH}.
\end{equation}
\end{thm}
Thus Hopf lengths shrink by $a_s$ and horizontal lengths by a factor comparable to $\sqrt{a_s}$. This collapse permits us to shorten homotopies on the universal covers of the links. The criterion in \S\ref{sec:3} uses continuation of short local geodesics and patchwork globalization as in Alexander, Kapovitch and Petrunin \cite{AKP}. Its application in \S\ref{sec:5} also uses the Euclidean cone theorem \cite[II.3.14]{BH}.

The flat metrics come from the parallel Hermitian forms for the Dunkl connections of Couwenberg, Heckman and Looijenga \cite{CHL}. The analysis near the mirrors requires a version of de Borbon and Panov's local product theorem \cite{dBP} in which the coordinates vary smoothly up to $s=1$ (\S\ref{sec:8}).

The choice of diffeomorphisms $\phi_s$ in \S\ref{sec:6} comes from applying Moser's method \cite{Mos} to the rescaled K\"ahler forms. The key to the sharp length estimate is a representation of the metric on a generic complex two-plane as a positive integral of the one-dimensional models above (\S\ref{sec:7}). Sections \ref{sec:9} and \ref{sec:10} establish existence of the flow and the horizontal estimate.

\section{Related work and consequences}\label{sec:2}

\parthead{Ramification}
The complement $M$ is aspherical by Deligne in the complexified real case \cite{Del} and by Bessis in general \cite{Bes}. Theorem~\ref{A} concerns the metric on the completion of its universal cover.

Charney and Davis studied finite branched covers of $S^3$ over three great circles \cite[Theorem 9.1]{CD1}. Panov and Petrunin proved Theorem~\ref{A} in rank two \cite[Theorem 1.2 and Corollary 8.5]{PP1}. For the braid arrangement $z_i=z_j$ they later used convex functions obtained by minimizing lengths of curves in the punctured plane to rule out geodesic loops in the ramification \cite{PP2}.

\parthead{The angle condition}
Panov and Petrunin \cite[Conjecture 2.3]{PP1} propose the following necessary and sufficient condition for the ramification of a complex hyperplane arrangement to be CAT(0). For each codimension-two intersection $L$ of hyperplanes, every complex line in $L^\perp$ must make an angle of at most $\pi/4$ with the normal line of some hyperplane containing $L$.

For a reflection arrangement, the sum of the orthogonal projections onto these normal lines is scalar on $L^\perp$, by irreducibility or because there are two orthogonal normals. Thus the mean squared length of the projections of a unit vector is $1/2$, which implies the angle condition. The proof of Theorem~\ref{A} uses a single system of weights on the whole arrangement and a positive parallel metric, leaving sufficiency in general open.

\parthead{Deligne complexes}
Charney and Davis \cite[Conjecture 3]{CD2} conjectured that the spherical Deligne complex of every finite Coxeter system, with its standard piecewise spherical metric, is CAT(1). They proved this conjecture for dihedral groups \cite[Proposition 4.4.5]{CD2}. Charney proved it in type $A_3$ \cite[Theorem 5.4]{Cha}, and Goldman and Herron in type $B_3$ \cite{GH}.

Allcock \cite[proof of Theorem 7.3]{All} proved that his ramification conjecture implies this CAT(1) conjecture of Charney and Davis. For the complexified reflection representation of a finite Coxeter group, he identified the inverse image of the real subspace in the ramification with the Euclidean cone on the spherical Deligne complex. By shrinking the imaginary coordinates he constructed a distance-nonincreasing retraction onto this cone. Thus if the ramification is CAT(0), the cone is convex and hence CAT(0), so its link is CAT(1).

Theorem~\ref{A} therefore establishes the Charney--Davis conjecture. Their link calculation \cite[\S{}4.4]{CD2} then implies that the Moussong metric on the Deligne complex of every finite-rank Artin group is CAT(0). In particular this complex is contractible.

\parthead{Other metrics}
A convex geodesic bicombing selects a constant-speed geodesic on $[0,1]$ for each ordered pair of points so that the distance between any two selected geodesics is convex in time. Haettel \cite[Theorem 8.1]{Hae1} constructed invariant metrics admitting such bicombings on Deligne complexes of types $A_n,B_n,\widetilde A_n$ and $\widetilde C_n$. He also proved that the Artin complexes of types $\widetilde A_n$ and $\widetilde C_n$ with their standard polyhedral metrics are CUB, meaning that they admit a unique convex geodesic bicombing \cite[Theorems 9.12 and 9.13]{Hae2}.

\parthead{The Artin $K(\pi,1)$ conjecture}
This conjecture asserts that the standard Salvetti complex of every Artin group is aspherical. Charney and Davis \cite{CD2} proved that it follows from contractibility of the Deligne complex, so the argument above gives another proof in finite rank.

Charney and Davis \cite{CD2} established asphericity for groups of type FC, meaning that any subset of Coxeter generators whose pairs generate finite subgroups itself generates a finite subgroup. Paolini and Salvetti \cite{PS} settled the affine case. Hoda and Huang \cite[Theorem 1.3]{HH} proved asphericity whenever every connected subdiagram of finite Coxeter type has type $A$, $B$ or $I_2$. OpenAI \cite{OAI} gives a separate proof in all finite ranks.

\parthead{K3 surfaces and singularities}
Allcock's branched-cover theorem \cite[Theorem 6.3]{All} reduces certain asphericity questions to two conditions on the tangent arrangements. Their complements must be aspherical and their ramifications CAT(0). For finite unitary reflection arrangements these conditions follow from the work of Deligne and Bessis and from Theorem~\ref{A}, respectively.

In particular, the moduli orbifolds of amply lattice-polarized K3 surfaces with fixed embedding type in the K3 lattice have contractible orbifold universal covers \cite[Theorem 7.4]{All}. Here the ample locus corresponds to the complement of the root hyperplanes in the period domain, with the polarization convention of Alexeev and Engel \cite[Corollary 4.8]{AE}. Allcock also deduces asphericity of the discriminant complements in semiuniversal deformations of all unimodal hypersurface singularities \cite[Theorems 8.1 and 8.3]{All}.

\section{A CAT(0) criterion by collapse of the link}\label{sec:3}
For a length space $(Y,d)$, write $C(Y,d)$ for its Euclidean cone. Denote the point at radius $r$ over $x\in Y$ by $rx$, identifying all points at radius zero. The cone metric is
\begin{equation}\label{eq:3}
 d_C(rx,ty)^2=r^2+t^2-2rt\cos\big(\min\{\pi,d(x,y)\}\big).
\end{equation}
By the Euclidean cone theorem \cite[II.3.14]{BH}, $C(Y,d)$ is CAT(0) if and only if its link $(Y,d)$ is CAT(1). The following criterion requires no local compactness.
\begin{thm}[Collapsing links]\label{C}
Let $Y$ be simply connected with complete length metrics $d_s, 0\le s<1$, inducing its topology. Suppose every cone $C(Y,d_s)$ is locally $\mathrm{CAT}(0)$ off its vertex. Assume
\begin{enumerate}
\item $d_s\le d_u$ for $u\le s$, and $d_s\le\epsilon_s d_0$ with $\epsilon_s\to0$ as $s\to1$,
\item for each $u<1$, the ratios $d_s(x,y)/d_u(x,y)$ tend to one uniformly over $x\ne y$ as $s\to u$.
\end{enumerate}
Then every $C(Y,d_s)$ is $\mathrm{CAT}(0)$.
\end{thm}
\begin{proof}
Fix $s$ and consider the link $(Y,d_s)$. To prove that it is locally CAT(1), take a small convex CAT(0) neighborhood of a unit point. Chords between nearby unit points avoid the tip and project to minimizing arcs by the planar sector description of cone geodesics \cite[I.5]{BH}. Realize the spherical comparison triangle on the Euclidean unit sphere. Its chords are the Euclidean comparison triangle by \eqref{eq:3}. Corresponding chord points have equal radii and angular parameters, so \eqref{eq:3} turns chord comparison into spherical comparison. A sufficiently small angular ball is convex by this same comparison from its center.

\step{The gap in homotopy widths}
For the fixed metric $d_s$, write $\ell$ for path length. Call a path \emph{short} if its length is less than $\pi$. By the no-conjugate-point theorem and continuation \cite[9.46--9.49]{AKP}, as one endpoint follows a short path $\alpha$ from $p$, the constant path at $p$ continues uniquely to a continuous family of local geodesics from $p$. Their lengths are bounded by the lengths of the corresponding prefixes. Call the last local geodesic the \emph{straightening} of $\alpha$. We parametrize the local geodesics at constant speed on $[0,1]$.

Replace the prefix on $[0,t]$ by its local geodesic rescaled to $[0,t]$, leaving the rest of $\alpha$ fixed. The prefix bound gives continuity even at $t=0$. This deforms $\alpha$ to its straightening without exceeding $\ell(\alpha)$. A short local geodesic straightens to itself. For fixed endpoints, straightening is locally constant in the uniform topology on short paths. Indeed, subdivide the continued family into finitely many local inverse branches of the endpoint map given by \cite[9.46]{AKP}. Adjacent branches agree near each transition by local uniqueness, so a sufficiently close path follows the same branches.

For paths $\alpha,\beta$ with the same endpoints, define their \emph{width} by $w=\inf_F\sup_t\ell(F_t)$, where $F$ ranges over continuous homotopies from $\alpha$ to $\beta$ fixing the endpoints and $F_t$ is the path at time $t$. Write $w_s$ for the width in $d_s$. If $w<\pi$, they have the same straightening. Going to it and back proves
\begin{equation}\label{eq:4}
 w=\max\{\ell(\alpha),\ell(\beta)\}\qquad\text{or}\qquad w\ge\pi.
\end{equation}

At time $u$, fix two paths with common endpoints and lengths at most $b<\pi$. By (ii) the metrics on $[0,u]$ are bilipschitz equivalent. Each parameter has a neighborhood where distances differ from its own by factors of at most two. A finite chain of such neighborhoods connects 0 to $u$, so both paths have finite $d_0$-length.

Their width $w_0$ is finite as well. Take a fixed-endpoint homotopy by simple connectivity. In $d_0$, replace each slice by a polygon on a common fine subdivision. The compact image admits a uniform radius on which nearby points are joined by unique continuously varying short segments in convex neighborhoods. Thus the polygons vary continuously and have uniformly bounded length. On the boundary paths perform these replacements one segment at a time by straightening prefixes.

Distance bounds pass to lengths, then to the supremum over slices and the infimum over homotopies.
Consequently $w_s$ is continuous by (ii), and $w_s\le\epsilon_s w_0\to0$ by (i). On $[u,1)$ the boundary lengths stay at most $b$. By \eqref{eq:4}, $w_s$ misses $(b,\pi)$, so $w_u\le b$.

Hence any two short paths with common endpoints straighten to the same local geodesic. For distances less than $\pi$, straighten a minimizing sequence to see that this geodesic realizes the distance. It is unique and depends continuously on its endpoints by local continuation. Patchwork globalization \cite[9.30]{AKP} gives CAT(1), as required.
\end{proof}

\section{The reflection cones}\label{sec:4}
We now construct the metrics $G_s$ of Theorem~\ref{B}. Assume throughout the construction that $\cA$ is essential and irreducible of positive rank. Write $n=\dim_{\C}V, m=|\cA|, c=n/m$. Number the mirrors $H_1,\ldots,H_m$. Choose complex linear forms $\alpha_i$ of norm one with kernel $H_i$, and let $P_i=\alpha_i^*\alpha_i$ be the orthogonal projection onto $H_i^\perp$. Write $D$ for ordinary differentiation. The projections satisfy the first identity below. The other two formulas define an endomorphism-valued one-form $A$ and connections $\nabla^s$ on $M$.
\begin{equation}\label{eq:5}
 c\sum_i P_i=I,\qquad A_z(v)w=c\sum_i\frac{\alpha_i(v)}{\alpha_i(z)}P_iw,\qquad\nabla^s=D-sA.
\end{equation}
The sum of the projections commutes with $W$, so the first identity follows by irreducibility and trace. Indeed an invariant orthogonal splitting would put each normal in one summand. The arrangement is also irreducible in the linear sense. Two nonorthogonal normal lines must lie in the same summand of any direct sum decomposition of the normal lines, since reflecting one in the other's mirror produces a normal with both coefficients nonzero. When $n\ge2$, evaluating on a normal gives $c<1$. Note that
\[
 A_z(v)w=A_z(w)v,\qquad A_z(z)=I.
\]

\parthead{Parallel metrics}
These are the Dunkl connections of Couwenberg, Heckman and Looijenga \cite[\S{}2.4]{CHL}. Since the logarithmic forms are closed, flatness reduces to $A\wedge A=0$. Group pairs of mirrors by their codimension-two intersection. In each such pencil the sum of the projections commutes with each reflection in the pencil, hence with its normal projection. On one mirror the other logarithmic differentials in the pencil restrict to the same form. Thus each residue is zero, leaving a polynomial of degree $-2$.

For $n\ge2$, Couwenberg, Heckman and Looijenga \cite[Theorems 3.8 and 3.1]{CHL} give a smooth family of Hermitian forms $j_s$ parallel for $\nabla^s$, starting at the original product and positive for $0\le s<1$. Writing $j_{s,z}$ for the form at $z\in M$, we have
\begin{equation}\label{eq:6}
 j_{1,z}\ge0,\qquad\ker j_{1,z}=\C z.
\end{equation}
Indeed the invariant weights are $sc$, with total exponent $\kappa_0=smc/n=s$. At a first loss of positivity the nonzero form of Theorem 3.8 would be positive semidefinite, with at least one positive eigenvalue. Theorem 3.1 excludes this for $s<1$ and gives \eqref{eq:6} at $s=1$. In rank one take $j_s=|z|^{-2s}|\dd z|^2$ for all $s$. Hermitian forms are linear in the first variable. We write $G_s=\Fr j_s$.

\parthead{Position and radius}
For $s<1$ set $a=a_s=1-s$, $E=E_s=z/a$, and $\Phi=\Phi_s=G_s(E,E)$. Since $\nabla^s$ is torsion free it is the Levi-Civita connection of $G_s$. Writing $\Hess_s$ for the Hessian with respect to this connection, we get
\begin{equation}\label{eq:7}
 \nabla^s_v E=v,\qquad \tfrac12\dd\Phi=G_s(E,\cdot),\qquad\tfrac12\Hess_s\Phi=G_s.
\end{equation}
On constant inputs $j_{s,\lambda z}=|\lambda|^{-2s}j_{s,z}$ by transport along the complex line through $z$, where the connection form is $-sI\,\dd\lambda/\lambda$. Thus $r_s=\sqrt{\Phi_s}$ scales by $|\lambda|^a$. Write $S_s=\{r_s=1\}$. Each positive ray meets $S_s$ once and $E=r_s\partial_{r_s}$. With $g_s$ the induced metric on $S_s$, we get
\[
 G_s=\dd r_s^2+r_s^2g_s,\qquad g_s=G_s|_{TS_s}.
\]
In particular $iz$ has length $a$ on $S_s$. We call the universal covers of $S_s$ and $M$ with their lifted metrics the \emph{regular covers}. Write $Y_s$ for the completion of the regular cover of $S_s$. The completion of the universal cover of $(M,G_s)$ is $C(Y_s)$.

Indeed the radial interval lifts as a product. Develop any rectifiable path in the plane by using its accumulated angular length as polar angle. This preserves length. Up to angle $\pi$ the chord length increases with the angle. If the path reaches angle $\pi$, the chord to its first point on the opposite ray and the radial bound thereafter give a lower bound equal to the sum of the endpoint radii. Conversely, for angular distance less than $\pi$ use chords over nearly shortest angular paths, and otherwise pass arbitrarily close to the vertex. This proves \eqref{eq:3} on the regular cover. The formula identifies all Cauchy sequences with radii tending to zero and gives the asserted completion at positive radii.

\section{Local products and the proof of Theorem~\ref{A}}\label{sec:5}
Fix $p\in V\smallsetminus\{0\}$. Call the mirrors through $p$ \emph{incident}, call the group generated by their reflections the \emph{incident group}, and let $T$ be their intersection, with $T=V$ if there are none. Form the graph on the incident normal lines by joining nonorthogonal pairs. The spans $N_j$ of its connected components give an orthogonal decomposition $T^\perp=\bigoplus_j N_j$. Each block is a reflection arrangement. Its reflections generate a subgroup acting only there and fixing $p$, so no new mirrors occur.

Write $A^p$ for the sum in \eqref{eq:5} over the incident mirrors only, in coordinates centered at $p$. With $m_j$ mirrors in $N_j$ we have
\begin{equation}\label{eq:8}
 R=c\sum_{H_i\ni p}P_i=0_T\oplus\bigoplus_j\lambda_j I_{N_j},\qquad\lambda_j=\frac{cm_j}{\dim_{\C} N_j}<1.
\end{equation}
Use symmetry and trace on each block. Since $R\le I$, a one-eigenspace would be orthogonal to all omitted normals, hence invariant under $W$, yet perpendicular to $p$. On $N_j$, the coefficient per mirror in \eqref{eq:5} for the smaller arrangement is $\dim_{\C}N_j/m_j$. Thus $sA^p$ restricts to the smaller system at time $\sigma_j=s\lambda_j$. Write $j^{(j)}_\sigma$ for the family of Hermitian forms constructed in \S\ref{sec:4} for this arrangement.
\begin{prop}[Local product]\label{result:1}
Near $p$ there are holomorphic coordinates $x=(x_T,(x_j))$, centered at $p$ with differential $I$ there, equivariant under the incident reflections and smooth in $s$ up to and including $s=1$, in which the following formulas hold for a spatially constant Hermitian form $j_{T,s}$ on $T$ and smooth positive functions $d_j$ on $[0,1]$.
\begin{equation}\label{eq:9}
 \nabla^s=D_x-sA^p,\qquad j_s=j_{T,s}\oplus\bigoplus_j d_j(s)j^{(j)}_{\sigma_j},\qquad E_s=\left(\frac pa+x_T,\left(\frac{x_j}{1-\sigma_j}\right)_j\right).
\end{equation}
Here $D_x$ denotes ordinary differentiation in the new coordinates, and $\ker j_{T,1}=\C p$. The formula for $E_s$ is for $s<1$.
\end{prop}
For a fixed $0<s<1$ compare the local product theorem of de Borbon and Panov \cite[Theorem 1.2]{dBP}. In \S\ref{sec:8} we give a proof that also controls the coordinates as $s$ varies.
\begin{lem}[Completion near an intersection]\label{result:2}
For each $s<1$ the completion of $(M,G_s)$ is $V$ with its usual topology. At every point of the completed universal cover over $p\ne0$, a neighborhood is isometric to a neighborhood of the origin in the product \eqref{eq:9} with each normal factor replaced by its completed universal cover.
\end{lem}
\begin{proof}
The projection from the regular cover is distance nonincreasing and extends to the completions.
We first identify the completion downstairs by induction on rank. In rank one $r=|z|^a/a$ gives the claimed topology at zero.

At $p\ne0$ take a chart as in Proposition~\ref{result:1}. By induction the completions of the normal factors have their usual topologies. Choose nested products of balls about the factor origins, measured in the factor metrics, with the larger closure inside the chart. In each cone factor these are radial sublevel sets. A path from the smaller product leaving the larger has length at least the least gap between corresponding radii, since each factor radius is 1-Lipschitz along paths. For points tending to the center the product distance tends to zero. Thus sufficiently near the center distances are exactly the distances in the full product. Indeed the same exit estimate applies to paths in either space, so in taking either infimum we may restrict to paths in the chart.

In particular the completion adds a single point locally at $p$ if $p$ is singular. Formula \eqref{eq:9} for $E_s$ extends $r_s$ continuously and positively across all such points, since $p/a\ne0$ and the normal radii tend to zero. Compactness on the Euclidean unit sphere and homogeneity give $r_s(z)\asymp |z|^a$ for fixed $s$.
A Cauchy sequence therefore has a Euclidean convergent subsequence. If its limit is zero, \eqref{eq:3} gives convergence to the vertex. Otherwise the local description applies. The exit estimate separates distinct nonzero centers, and the radius separates them from zero. This proves the first assertion.

For the lifting assertion, put $M_p=V\smallsetminus\bigcup_{H_i\ni p}H_i$. For a sufficiently small Euclidean ball $B$ centered at $p$, the composite
\[
 B\cap M\longrightarrow M\longrightarrow M_p
\]
is a homotopy equivalence by radial contraction about $p$. In particular the first map induces an injection on fundamental groups. For a product neighborhood $U$ as above, choose a smaller product $U'$ with $U'\subset B\subset U$, all in the chart. The inclusion $U'\cap M\to U\cap M$ is a homotopy equivalence by dilation in product coordinates. Thus $\pi_1(U\cap M)\to\pi_1(M)$ is injective as well.

Each component over $U\cap M$ is consequently its universal cover, the product of the tangential ball with the truncated universal covers of the regular normal cones. A Cauchy sequence projecting to $p$ eventually stays in one component. Indeed sufficiently late terms can be joined by regular paths shorter than the cost of leaving $U$. The same exit estimate, applied upstairs and in the full product of covers, identifies distances near the center. Here the diameter of the part with all radii less than $\delta$ is $O(\delta)$ even upstairs, by the route through arbitrarily small radii in each factor. Passing to completions proves the assertion.
\end{proof}

\parthead{Deduction of Theorem~\ref{A}}
We prove that $C(Y_s)$ is CAT(0) for all $0\le s<1$ by induction on rank. In rank one the lifted link is a line. Otherwise every normal factor in Lemma~\ref{result:2} has smaller rank and occurs at time $s\lambda_j<1$. By induction the completed lifted cone is locally CAT(0) off the vertex.

It follows as in \S\ref{sec:3} that $Y_s$ is locally CAT(1). It is also simply connected. To approximate a loop, subdivide it finely, choose nearby vertices in the regular cover and join them by short regular paths, using the definition of the completed length metric. Short geodesics in local CAT(1) balls give a homotopy to this nearby loop in the simply connected regular cover.

The maps $\phi_s$ of Theorem~\ref{B} restrict to diffeomorphisms $S_0\to S_s$. Lift these to identify the universal covers. By \eqref{eq:1} the identifications extend to the completions. Write $d_s$ for the distance of $Y_s$ transported to $Y_0$. Then
\[
 (a_s/a_u)d_u\le d_s\le d_u\quad(u\le s),\qquad d_s\le C'\sqrt{a_s}\,d_0.
\]
The last bound uses \eqref{eq:2} and orthogonality of the horizontal and Hopf directions. Theorem~\ref{C} proves the induction.

At $s=0$ we recover the prescribed Euclidean metric. In general split $V$ into its common fixed space and the spans of the connected components of the same graph formed using all mirrors. Each reflection acts in one factor, so the complement, its Riemannian universal cover and the completion split as products. This proves Theorem~\ref{A}.\hfill$\square$

\section{Moving the points}\label{sec:6}
For the metrics $G_s$ of \S\ref{sec:4}, we construct the vector field generating the diffeomorphisms $\phi_s$ of Theorem~\ref{B}. A dot denotes differentiation in $s$ at fixed $z$. Define the complex bilinear form $\cB_z(v,w)=j_{s,z}(A_z(v)w,z)$. Differentiating the last identity in \eqref{eq:7} gives
\[
 \dot G_s=\tfrac12\Hess_s\dot\Phi_s+\tfrac1a\Fr\cB_z.
\]
Indeed $\dot\nabla=-A$, and $\dd\Phi_s/2$ pairs with $E=z/a$.

As in modified Ricci flow, pulling back along a gradient flow can absorb a Hessian term in the metric derivative. To specify the gradient, let $\omega_s(v,w)=G_s(iv,w)$ be the K\"ahler form of $G_s$ and apply Moser's method to keep the pullback of $\omega_s/a$ fixed. By \eqref{eq:7} this form has primitive $\beta_s=-\dd\Phi_s(i\,\cdot)/(4a)$. Choose the velocity field $X_s$ by Moser's equation $(\omega_s/a)(X_s,\cdot)=-\dot\beta_s$. Writing $B_s=G_s^{-1}\dot G_s$, we get
\begin{equation}\label{eq:10}
 X_s=-\tfrac14\grad_{G_s}\big(\dot\Phi_s+\Phi_s/a\big)=-E/a-\tfrac12 B_s E.
\end{equation}
The gradient term involving $\dot\Phi_s$ cancels the Hessian above, since the Lie derivative of a metric along a gradient is twice the Hessian.
The second expression follows by differentiating $\dd\Phi_s/2=G_s(E,\cdot)$ and using $\dot E=E/a$. In particular
\[
 \dot\Phi_s+\dd\Phi_s(X_s)=0,\qquad X_s(\lambda z)=\lambda X_s(z)+\lambda z\log|\lambda|/a,
\]
the latter by homogeneity of $G_s$. Let $\phi_s$ be the local flow of $X_s$ starting at the identity at $s=0$. The first identity gives $r_s\circ\phi_s=r_0$. The second shows that $\phi_s$ respects rotations and intrinsic dilations (multiplication by $t^{1/a}$ at time $s$). In fact $\partial_s(t^{1/a})=t^{1/a}\log(t)/a^2$, precisely the extra scaling term. For the pullback $Q_s=\phi_s^*G_s$ we obtain
\begin{equation}\label{eq:11}
 \frac{\dd}{\dd s}Q_s=\phi_s^*(\dot G_s+\cL_{X_s}G_s)=\frac1a\phi_s^*\big(\Fr\cB-G_s\big).
\end{equation}
Here $\cL$ denotes Lie differentiation. The right side involves only the metric and connection at the current parameter.
\begin{prop}[Sharp comparison]\label{result:3}
For every regular $z$, every $v$ and $0\le s<1$,
\begin{equation}\label{eq:12}
 |j_{s,z}(A_z(v)v,z)|\le j_{s,z}(v,v).
\end{equation}
\end{prop}
\noindent At $s=0$ this is the triangle inequality applied to $\sum_i c\,\alpha_i(v)^2\,\overline{\alpha_i(z)}/\alpha_i(z)$, by \eqref{eq:5}. In rank one the two sides are equal.

Fix a regular point and consider ordinary straight lines of unit initial speed in the cone metric. By \eqref{eq:7}, inequality \eqref{eq:12} says that the second derivative of squared intrinsic radius has its extremes in the radial and Hopf directions, just as in rank one. In particular, at $s=1/2$ the squared radius is convex.

This would be immediate for a positive integral of one-dimensional cone metrics pulled back by linear forms. We prove just such a formula on each generic complex two-plane in \S\ref{sec:7}.

By \eqref{eq:11} the logarithmic derivative of the squared length of any transported vector lies between $-2/a$ and zero. Integration gives \eqref{eq:1} wherever the flow exists. The extremes are attained because
\[
 \cB_z(z,z)=j_{s,z}(z,z),\qquad\cB_z(iz,iz)=-j_{s,z}(z,z).
\]
The flow carries the radial and Hopf lines to their counterparts by the scaling law.

On the initial unit link let $Z(z)=iz$. The positive semidefinite form $Q_s-a^2Q_0$ vanishes on $(Z,Z)$, so it vanishes on $(Z,\cdot)$ by Cauchy--Schwarz. Thus transported horizontals stay horizontal. Combined with tangency to the unit link, this says $j_{s,z}(v,z)=0$ at the current point. For $v=v_s=\dd\phi_s(v_0)$, equation \eqref{eq:11} gives
\begin{equation}\label{eq:13}
 \frac{\dd}{\dd s}\log\frac{G_s(v,v)}a=\frac{\Fr j_{s,z}(A_z(v)v,E_s)}{j_{s,z}(v,v)}.
\end{equation}
Once the flow is known to exist (\S\ref{sec:9}), the horizontal estimate \eqref{eq:2} follows by integration from the uniform bound on the right side of \eqref{eq:13} proved in \S\ref{sec:10} for $s$ near $1$.

\section{A positive integral on a two-plane}\label{sec:7}
Fix $0<s<1, n\ge2$, and write $j_y=j_{s,y}$. Given regular $z$, take $v$ regular and independent of $z$ such that $y(u)=z+uv$ meets the mirrors at distinct points $u_i$. These conditions exclude only finitely many proper linear subspaces of choices for $v$.
\begin{prop}[Elementary cones on a line]\label{result:4}
There is a finite positive measure $\nu$ on $\C$, with smooth density off the $u_i$, such that for all regular $y=y(u)$ and $\xi,\eta\in\C$,
\begin{equation}\label{eq:14}
 j_y(\xi z+\eta v,\xi z+\eta v)=\int_{\C}|\eta-t\xi|^2|u-t|^{-2s}\,\dd\nu(t).
\end{equation}
\end{prop}
\begin{proof}[Proof of Proposition~\ref{result:3} from Proposition~\ref{result:4}]
Polarizing gives
\[
 j_{y(u)}(v,y(u))=\int_{\C}\overline{(u-t)}\,|u-t|^{-2s}\,\dd\nu(t).
\]
Writing $u=x_1+ix_2$, apply $\partial_u=\tfrac12(\partial_{x_1}-i\partial_{x_2})$ at $u=0$. Choose a local holomorphic parallel coframe $F$, so that $F$ identifies each tangent space isometrically with $\C^n$ and sends parallel fields to constant vectors. Parallelism gives $F'=-sF A_{y(u)}(v)$. Thus differentiating $\langle Fv,Fy(u)\rangle$ gives $-s j_z(A_z(v)v,z)$, since the second argument is conjugate linear. On the right the derivative of the kernel is locally integrable. Indeed the boundary term on deleting a circle of radius $\delta$ about $u$ is $O(\delta^{2-2s})$, so the ordinary derivative off the diagonal is also the distributional derivative. Convolution locally with a smooth density gives the classical formula. Thus
\[
 \cB_z(v,v)=\int_\C\frac{\bar t}t |t|^{-2s}\,\dd\nu(t),\qquad j_z(v,v)=\int_\C|t|^{-2s}\,\dd\nu(t).
\]
The integrals away from the moving singularity can be differentiated by domination since $\nu$ is finite.
The triangle inequality and density prove \eqref{eq:12}.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{result:4}]
The construction of $\nu$ uses two integrations. The first defines a parallel metric on the space of linear relations among the mirror equations. The second recovers the given metric on $V$ up to scale.

\step{Two complementary equations}
By \eqref{eq:5} the map $b\mapsto(\sqrt c\,\alpha_i(b))_i$ identifies $V$ isometrically with a subspace of $\C^m$. Write $b_i$ for its coordinates and $e_i$ for the standard basis vectors of $\C^m$. Let $P$ be the orthogonal projection onto that image and $Q=I-P$. Set
\[
 D(u)=\diag\big((u-u_i)^{-1}\big),\qquad\mathcal R=\{h\text{ a complex row on }\C^m:hP=0\}.
\]
Along the line, the parallel equation on columns $b\in V$ and a companion equation on relations $h\in\mathcal R$ are
\begin{equation}\label{eq:15}
 b'(u)=sPD(u)b(u),\qquad h'(t)=sh(t)D(t)Q.
\end{equation}
Indeed $D(u)_{ii}=v_i/y_i(u)$ in the new coordinates, so compression to $V$ gives $A_{y(u)}(v)$. For local solutions form the one-form
\begin{equation}\label{eq:16}
 \Theta(h,b)=(u-t)^{-s}h(t)\big(D(t)\,\dd t-D(u)\,\dd u\big)b(u).
\end{equation}
It is closed on each branch. After division by $s(u-t)^{-s}$, the coefficient of $\dd t\wedge\dd u$ in $\dd\Theta$ is
\[
 h\left(\frac{D(t)-D(u)}{u-t}-D(t)(Q+P)D(u)\right)b=0.
\]

\step{The two integrations}
Write $\dd A$ for planar area. Take local parallel $j$-orthonormal frames $b_k(u)$ of $V$.
On overlaps these frames differ by constant unitary matrices. For a row $h\in\mathcal R$ at a regular point $t$ define
\begin{equation}\label{eq:17}
 K_t(h,h)=\int_\C\sum_k|hD(u)b_k(u)|^2|u-t|^{-2s}\Area(u).
\end{equation}
All integrals exclude the punctures $u_i$ and the diagonal $u=t$. To prove that $K$ is a parallel Hermitian metric for the row equation in \eqref{eq:15}, we first prove invariance under parallel transport.

Let $t$ move along a smooth arc in $\C\smallsetminus\{u_i\}$ and transport $h$ along it. On the resulting family of punctured $u$-planes consider the two-form
\[
 \Omega=\frac i2\sum_k\Theta(h,b_k)\wedge\overline{\Theta(h,b_k)}.
\]
This form is closed by \eqref{eq:16} and the calculation following it. It is single valued because the frame changes are unitary and continuation of $(u-t)^{-s}$ contributes only a phase. Its restriction to the fiber over $t$ is the integrand in \eqref{eq:17}.

Truncate the planes at radius $\epsilon^{-1}$ and delete disks of radius $\epsilon$ about the $u_i$ and the moving point $t$. For sufficiently small $\epsilon$ the disks stay disjoint along the arc. Stokes' theorem identifies the difference of the two end integrals with the integrals over the boundary tubes, up to orientation. The estimates below show that the latter tend to zero. Thus parallel transport preserves $K$. If $K_t(h,h)=0$, the columns span $V$ at each regular $u$, so $hD(u)|_V=0$. Taking residues gives $h_i b_i=0$ for every $b\in V$. No coordinate vanishes identically on $V$, hence $h=0$.

With local parallel $K$-orthonormal frames $h_l(t)$, set
\begin{equation}\label{eq:18}
 j'_u(b,b)=\int_\C\sum_l |h_l(t)D(t)b|^2|u-t|^{-2s}\Area(t).
\end{equation}
Now transport the column $b$ along an arc in the $u$-plane and integrate over the $t$-planes. The same closed two-form construction applies because the first integration has given unitary frame changes for the rows.
It follows that $j'$ is parallel on the full bundle with fiber $V$. Vanishing of \eqref{eq:18} would force $QD(t)b=0$, with residues $b_i Qe_i$. Since $Q_{ii}=1-c>0$, this forces $b=0$.

\step{Boundary estimates for both integrations}
In a local fiber coordinate $w$ and a real parameter $\tau$ on the base arc, write a summand's one-form as $f\,\dd w+g\,\dd\tau$. We need integrability of $|f|^2$ in the fiber. On a tube $|w|=\rho$ the absolute value of the pulled-back two-form is bounded, term by term, by
\[
 C\rho\,|f|\,|g|\,\dd\arg(w)\,\dd\tau.
\]
The bounds below are uniform along the compact arc.

At the moving diagonal take $w=u-t$. For the first integration the numerator in \eqref{eq:16} contains
\[
 D(t)\,\dd t-D(u)\,\dd u=\big(D(t)-D(t+w)\big)\,\dd t-D(t+w)\,\dd w.
\]
The coefficient of $\dd t$ vanishes to first order. Thus $f=O(|w|^{-s})$ and $g=O(|w|^{1-s})$. Interchanging variables gives the same bounds. The fiber area is integrable since $s<1$, and the tube contributes $O(\epsilon^{2-2s})$.

At the $i$-th fixed puncture the residues in \eqref{eq:15} are $b\mapsto sb_iPe_i$ and $h\mapsto sh_i e_i^{\mathsf T}Q$. They have rank one with respective nonzero eigenvalues $sc$ and $s(1-c)$, since $P_{ii}=c$. Denote the relevant eigenvalue by $\delta\in(0,1)$. Writing either system on columns, with residue $R$ and regular part $F$, a fundamental matrix is
\[
 H(w)w^R,\qquad H(0)=I,\qquad wH'=[R,H]+wFH,
\]
where $w$ is centered at the puncture. Indeed $kI-\ad R$ has uniformly bounded inverses for $k\ge1$, so the series for $H$ converges by the majorant argument in \S\ref{sec:8}.

The $i$-th coordinate vanishes on $\ker R$. Its contribution from $H(w)\ker R$ is therefore $O(|w|)$, and the other eigenspace contributes $O(|w|^\delta)$. This compensates for the simple pole of the $i$-th diagonal entry.
We get $f=O(|w|^{\delta-1}), g=O(1)$, and a tube integral of order $O(\epsilon^\delta)$.

At infinity let $w$ denote the affine fiber parameter. The leading coefficient of either equation is
$sI/w$. Factoring out $w^s$ leaves a regular equation in $1/w$. The leading term $I/w$ of $D(w)$ pairs to zero since $hb=0$, and the factor of order $|w|^{-s}$ in \eqref{eq:16} cancels the growth of the parallel solution. Thus $f=O(|w|^{-2}), g=O(1)$ and the outer tube contributes $O(\epsilon)$. These bounds also give the required fiber integrability at the fixed punctures and at infinity.

\step{Recovering the metric}
Write $j'_u=j_{y(u)}(T\cdot,\cdot)$. The endomorphism $T$ is parallel, hence holomorphic.
In a parallel frame near a puncture its constant matrix $T_0$ commutes with the monodromy $e^{2\pi iR}$. The eigenvalues $0,sc$ of $R$ are distinct modulo integers, so $T_0$ commutes with $R$. In the original frame
\[
 T=H(w)w^R T_0w^{-R}H(w)^{-1}=H(w)T_0H(w)^{-1}.
\]
Thus $T$ extends across the puncture. At infinity the scalar factors $w^s$ cancel in the same way. It follows that $T$ is constant on the projective line. Parallelism now forces it to commute with every residue $scP_i$ in the original $V$ coordinates. Each normal is an eigenvector, and commuting with its projection forces any nonorthogonal normal to have the same eigenvalue. Connectedness makes $T$ scalar.

Rescale \eqref{eq:18} by a positive constant to obtain $j$. Since $D(t)(z+tv)=v$ and the rows annihilate $V$,
\[
 h_l(t)D(t)(\xi z+\eta v)=(\eta-t\xi)h_l(t)D(t)v.
\]
This gives \eqref{eq:14} with $\dd\nu$ the same positive multiple of $\sum_l |h_l(t)D(t)v|^2\Area(t)$. The density is smooth off the punctures, integrable there by the fixed-puncture estimate, and $O(|t|^{2s-4})$ at infinity.
\end{proof}

\section{Product coordinates through the endpoint}\label{sec:8}
\begin{proof}[Proof of Proposition~\ref{result:1}]
Write $y=z-p$ and $A=A^p+\Psi$ in these coordinates. The contribution $\Psi$ of the mirrors not containing $p$ is holomorphic near zero. We first change the parallel frame, then integrate this change to coordinates.

\step{Removing the regular part}
We seek a holomorphic matrix $U$ with $U(0)=I$ and
\begin{equation}\label{eq:19}
 \dd U=sA^p U-sUA.
\end{equation}
First impose \eqref{eq:19} only on the Euler field $Y(y)=y$. Since $A^p(Y)=R$, the resulting equation is
\[
 YU=s[R,U]-sU\Psi(Y).
\]
The term $\Psi(Y)$ has no constant term. For the homogeneous part $U_k$ of degree $k\ge1$ this gives
\[
 (kI-s\ad R)U_k=-s\sum_{\ell<k}U_\ell\big(\Psi(Y)\big)_{k-\ell},\qquad\ad R(B)=[R,B].
\]
In a unitary eigenbasis of $R$ the divisors are $k-s(\lambda-\lambda')$, where $0\le\lambda,\lambda'\le\|R\|<1$. The inverses are therefore bounded by a constant $D_0$, even for $s$ in a small complex neighborhood of $[0,1]$. If $b_k$ bounds the sum of the coefficient norms of $s\Psi(Y)$ in degree $k$, the recurrence gives the convergent majorant
\[
 \frac{\|I\|}{1-D_0\sum_{k\ge1}b_kt^k}
\]
on a common small disk, taking $b_k$ from a convergent majorant of the given holomorphic term.
Uniqueness makes $U$ equivariant under the incident group.

To recover the other derivatives, consider the error
\[
 \Xi=\dd U-sA^p U+sUA.
\]
On each incident mirror equivariance makes $U$ commute with its reflection and hence with $P_i$. The coefficient of $\dd\alpha_i/\alpha_i$ in $\Xi$ is therefore divisible by $\alpha_i$, so $\Xi$ is holomorphic on the whole ball. Flatness of both connections gives
\[
 \dd\Xi-sA^p\wedge\Xi-s\Xi\wedge A=0.
\]
Contracting with $Y$ and using $\Xi(Y)=0$ gives $\cL_Y\Xi=s[R,\Xi]-s\Xi\Psi(Y)$. A homogeneous one-form whose coefficients have degree $k-1$ has dilation weight $k$. Thus the first nonzero term of $\Xi$ would be killed by $kI-s\ad R$ for some $k\ge1$, which proves \eqref{eq:19}.

\step{Integrating the change of frame}
For the connection $D_y-sA^p$ determined by the incident mirrors, choose a local holomorphic parallel coframe, written $F\,\dd y$, so $\dd F=-sFA^p$. By \eqref{eq:19}, $\dd(FU)=-sFUA$, so $FU\,\dd y$ is a parallel coframe for the original connection.
Both forms are closed by torsion freeness. We will produce a change of coordinates identifying them.

The difference $F(U-I)\,\dd y$ has primitive $FZ$, where
\[
 Z(y)=\int_0^1 t^{-sR}\big(U(ty)-I\big)y\,\dd t.
\]
Indeed $F(ty)=F(y)t^{-sR}$ on a radial branch. By the homotopy formula, differentiating the radial integral from a positive cutoff to one gives the difference form minus its pullback by the cutoff dilation.
This pullback is $O(t^{2-s\|R\|})$ on regular compact sets. Since $U(ty)-I=O(t|y|)$, the formula defines a single-valued equivariant holomorphic field $Z=O(|y|^2)$ across the mirrors, smoothly up to $s=1$.

Set $U_b=I+b(U-I)$ and $\omega_b=FU_b\,\dd y$ for $0\le b\le1$. These forms are closed by linearity. On a sufficiently small ball $U_b$ is invertible and the flow $\psi_b$ of $V_b=-U_b^{-1}Z$ exists up to $b=1$, since $V_b=O(|y|^2)$. Equivariance makes the flow preserve each mirror. On continued branches,
\[
 \frac{\dd}{\dd b}\psi_b^*\omega_b=\psi_b^*\big(\dd(FZ)+\dd(\omega_b(V_b))\big)=0.
\]
Thus $\psi_1$ pulls the original coframe back to the model coframe. The coordinates $x=\psi_1^{-1}(y)$ give the first identity in \eqref{eq:9}. They are tangent to the identity and depend smoothly on $s$ on a common neighborhood.

\step{Splitting the metric}
For $0<s<1$ a full turn $x_j\mapsto e^{2\pi it}x_j, 0\le t\le1$, acts on parallel vectors by $e^{2\pi i\sigma_j}$ on $N_j$ and trivially elsewhere. Since $0<\sigma_j<1$, invariance of the metric forces $N_j$ to be orthogonal to all other factors. Transport along those factors fixes its vectors, so the block metric depends only on $x_j$. The tangent metric is constant.

The inclusion of a small regular block ball into the full block complement is a homotopy equivalence by dilation. Thus the local block form at a basepoint is invariant under the entire block holonomy group and extends by parallel transport to the full complement. Compare it with $j^{(j)}_{\sigma_j}$ along a generic affine line through that point. The parallel endomorphism argument of \S\ref{sec:7} gives proportionality at the basepoint, hence everywhere by parallelism. In rank one proportionality is automatic.

The vector field $\big(x_T,(x_j/(1-\sigma_j))_j\big)$ already has covariant derivative $I$. Its difference from $E_s$ is parallel, hence tangential by the turns and constant. Taking the limit at the center, where the chart has differential $I$, gives the translation $p/a$ in \eqref{eq:9}. The formulas extend to $s=0$ by continuity.

Finally, in these coordinates the vector $(\dd x_s)_z(z)=aE_s$ tends to $p$ as $s\to1$. Thus \eqref{eq:6} puts the entire kernel in the tangent factor, along $\C p$. Evaluating the block ratios at a fixed regular chart point gives smooth positive scales $d_j(s)$ up to $s=1$, since $\sigma_j\le\lambda_j<1$.
\end{proof}

\section{Continuation of the flow}\label{sec:9}
Fix $0\le s\le S<1$. Write $|\cdot|$ for the Euclidean norm and $\|\cdot\|_s$ for the norm of $G_s$. In a product chart the latter includes the factors $d_j(s)$. The estimates in this section are uniform in $s$ on the indicated interval.
\begin{lem}\label{result:5}
On bounded balls $\|\cdot\|_s$ dominates a fixed multiple of the Euclidean norm. A smooth tensor with $d=0,1$ or $2$ vector inputs and one vector output, sending tangent inputs on every mirror to tangent outputs there, has bounded metric operator norm on smaller balls. For $d=0$ this means a field tangent to every mirror. The bound is uniform for families with bounded smooth derivatives.
\end{lem}
\begin{proof}
Argue by induction near the Euclidean unit sphere, using \eqref{eq:9}. The lower bound follows from the smaller factors and the constant tangent metric. For output in $N_j$, freeze the other variables and expand inputs from the other factors in Euclidean bases. Their coefficients are bounded for unit inputs by the lower bound. These basis vectors are tangent to every mirror of the $j$-th block, so the remaining tensor satisfies the induction hypothesis there. Tangential output needs only the lower bound. The charts preserve the tangency condition. Use a finite cover. In rank one the sphere is regular.

At $r\xi, |\xi|=1$, the norm on constant vectors scales by $r^{-s}$. Thus for $r\le1$ a tensor with $d\ge1$ gains $r^{s(d-1)}$ on rescaling to the sphere. A tangent field $L$ vanishes at zero by essentiality. Apply the sphere estimate to $L(r\,\cdot)/r$, which has uniformly bounded derivatives, gaining $r^{1-s}$. The lower bound scales as well.
\end{proof}

The metric derivative $B_s=G_s^{-1}\dot G_s$ in \eqref{eq:10} is taken at fixed $z$. To express it in the moving chart $x=x_s(z)$, write $G_s=x_s^*G_s^0$ and put
\[
 Y=\dot x_s\circ x_s^{-1},\qquad K=\nabla^sY=D_xY-sA^p(Y),\qquad B_s^0=(G_s^0)^{-1}\dot G_s^0.
\]
Here $\dot G_s^0$ is taken at fixed $x$. Differentiating the pullback adds $\cL_Y G_s^0$ to $\dot G_s^0$, so in the chart
\begin{equation}\label{eq:20}
 B_s=B_s^0+K+K^\dagger,
\end{equation}
where $K^\dagger$ denotes the adjoint in the product metric. The field $Y$ is holomorphic and equivariant under the incident group. In particular $\alpha_i(Y)$ is divisible by $\alpha_i(x)$ for every incident mirror, so $K$ extends holomorphically and equivariantly across all the mirrors.
\begin{lem}[Adjoint estimate]\label{result:6}
In a product chart centered at $p\ne0$, write $r_j=|x_j|$ and $E=E_s$. Subscripts $T$ and $j$ denote components in $T$ and $N_j$, respectively. On a smaller chart,
\[
 |(K^\dagger E)_j|\le Cr_j,\qquad |(K^\dagger E)_T|\le C.
\]
\end{lem}
\begin{proof}
Write $G_j$ for the scaled metric on $N_j$ and $K_{kj}$ for the block of $K$ from $N_j$ to $N_k$, allowing $T$ as a block index. For $e\in N_j$,
\[
 G_j((K^\dagger E)_j,e)=G_j(E_j,K_{jj}e)+\sum_{k\ne j}G_k(E_k,K_{kj}e).
\]
We estimate the first contribution in the block metric and the remaining ones as Euclidean covectors.

By the sphere bounds of Lemma~\ref{result:5} applied in the smaller system and homogeneity,
\begin{equation}\label{eq:21}
 \|E_j\|_s\le Cr_j^{1-\sigma_j},\qquad\|w\|_s\ge C^{-1}r_j^{-\sigma_j}|w|\quad(w\in N_j).
\end{equation}
For the first bound use the tangent field $x_j\mapsto x_j/(1-\sigma_j)$. By equivariance, $K_{jj}$ preserves each mirror tangent space on that mirror. Lemma~\ref{result:5} bounds its metric operator norm, hence also that of its adjoint. Applying both inequalities in \eqref{eq:21} gives
\[
 |K_{jj}^\dagger E_j|\le Cr_j^{\sigma_j}\|E_j\|_s\le C'r_j.
\]

For $k\ne j$, the map $K_{kj}$ vanishes at $x_j=0$. There it intertwines the action of the $j$-th reflection group on $N_j$ with the trivial action on the output. It therefore kills every generating normal line. Fix $|e|=1$.
For $k\ne T$ the fields
\[
 x_k\longmapsto r_j^{-1}K_{kj}(x)e
\]
have uniformly bounded derivatives in $x_k$. Indeed all those derivatives of the numerator vanish at $x_j=0$, so the mean value estimate in $x_j$ gives the factor $r_j$. The fields are tangent to the $k$-th mirrors by equivariance under the $k$-th group, which fixes $e$. Lemma~\ref{result:5} for fields on $N_k$ gives
\[
 |G_k(E_k,K_{kj}e)|\le\|E_k\|_s\,\|K_{kj}e\|_s\le Cr_j.
\]
This estimate is independent of the distance from $x_k$ to each individual mirror. For $k=T$ the same bound follows directly from smoothness and vanishing at $x_j=0$.

Thus the sum over $k\ne j$ is a covector of Euclidean norm $O(r_j)$. The inverse of $G_j$ is bounded in Euclidean norm by \eqref{eq:21}, so its dual vector is $O(r_j)$ as well. For input $e\in T$, apply the field estimate to $K_{kT}e$ without division by $r_j$. This gives a bounded covector on $T$, whose metric is uniformly positive definite.
\end{proof}

\begin{prop}\label{result:7}
The field $X_s$ of \eqref{eq:10} has a flow between any two times in $[0,1)$.
\end{prop}
\begin{proof}
We first show by induction on rank that $B_sE_s$ has bounded Euclidean norm on the Euclidean unit sphere. In rank one $B_s=-2\log|z|\,I$. In higher rank we prove in each chart at $p\ne0$ that
\begin{equation}\label{eq:22}
 |(B_sE)_j|\le Cr_j(1+|\log r_j|),\qquad |(B_sE)_T|\le C.
\end{equation}
In \eqref{eq:20} the adjoint term is covered by Lemma~\ref{result:6}. The smooth equivariant field $KE$ has $j$-component zero at $x_j=0$, hence of size $O(r_j)$. For the remaining term, \eqref{eq:9} gives
\[
 (B_s^0)_j=\frac{\dot d_j}{d_j}I+\lambda_j B^{(j)}_{\sigma_j}(x_j),\qquad B_\sigma^{(j)}(r\xi)=B_\sigma^{(j)}(\xi)-2\log r\,I.
\]
Since $E_j(r\xi)=rE_j(\xi)$, the inductive sphere bound proves \eqref{eq:22} in the normal blocks. The tangential term is bounded by smoothness. A finite cover of the sphere completes the induction.

The scaling law for $X_s$ now gives
\[
 \left|\frac{\dd}{\dd s}\log|z|\right|\le C(1+|\log|z||)
\]
along any trajectory. Thus the trajectory stays in a compact Euclidean annulus on the given time interval. Its Euclidean speed is bounded there, so at a finite stopping time it has a limit $p\ne0$. In the chart centered at $p$ the velocity is
\[
 \dot x=Y-E/a-\tfrac12 B_sE.
\]
Equivariance gives $Y_j=O(r_j)$, so \eqref{eq:22} implies $|\dot r_j|\le Cr_j(1+|\log r_j|)$. Since $\int_0^\epsilon \dd r/(r(1+|\log r|))=\infty$, no $r_j$ can approach zero in finite time. Hence $p$ is regular and the flow continues. This works in both time directions, so the maps $\phi_s$ are diffeomorphisms.
\end{proof}

\section{The horizontal scale}\label{sec:10}
It remains to prove \eqref{eq:2} for $n\ge2$. We first show that the squared norm of $z$ vanishes to first order at $s=1$.
\begin{lem}\label{result:8}
At regular points, as $s\to1, H_s(z)=j_{s,z}(z,z)=ah+O(a^2)$ with a spatially constant $h>0$.
\end{lem}
\begin{proof}
Let $\partial_v$ and $\bar\partial_v$ denote differentiation in $\tau$ and $\bar\tau$ at zero along $z+\tau v$. Parallelism gives
\[
 \partial_v H_s=a\,j_{s,z}(v,z),\qquad\bar\partial_v\partial_v H_s=a^2j_{s,z}(v,v).
\]
By \eqref{eq:6} the coefficient of $a$ is real, nonnegative and has zero holomorphic derivative, hence is constant.
If it vanished, $\Phi_s=H_s/a^2$ would have a smooth limit on the regular set, homogeneous of degree zero under complex scaling. On a generic affine line it would be strictly subharmonic by the second identity.
Each $\Phi_s$ is subharmonic and bounded near the finite crossings by the product description, hence extends subharmonically. The maximum principle on small disks bounds the limit there by its values on the regular boundary circles. Thus the limit extends subharmonically too. It is bounded at infinity by homogeneity and regularity of the line direction, contradicting Liouville's theorem for subharmonic functions.
\end{proof}

\begin{prop}[Horizontal comparison]\label{result:9}
For $s<1$ sufficiently close to $1$, uniformly in regular $z$,
\[
 |j_{s,z}(A_z(v)v,E_s)|\le Cj_{s,z}(v,v)\qquad\text{if }j_{s,z}(v,z)=0.
\]
\end{prop}
\begin{proof}
By homogeneity take $|z|=1, j_{s,z}(v,v)=1$. Use the chart of Proposition~\ref{result:1} centered at a point $p$ of this sphere. Write $v_T,v_j$ and $E_T,E_j$ for the components of $v$ and $E_s$ in \eqref{eq:9}. The normal parameters stay below one by a fixed margin. In particular all $E_j$ have bounded metric norm by Lemma 5. By \eqref{eq:9} and smoothness, $j_{T,s}(p,\cdot)=O(a)$. In chart coordinates the vector $z$ is $aE_s=(p+ax_T,(aE_j)_j)$. Evaluate at one fixed regular chart point and use Lemma~\ref{result:8} to get
\[
 j_{T,s}(p,p)=ah+O(a^2),\qquad j_{T,s}(p,E_T)=h+O(a).
\]
In particular $j_{T,s}(\cdot,E_T)$ is bounded in the Euclidean dual norm. Write $v_T=bp+w$ in a fixed splitting.
The squared tangent norm is at least
\[
 j_{T,s}(w,w)-|j_{T,s}(w,p)|^2/j_{T,s}(p,p),
\]
uniformly positive definite on the complement since the subtracted term is $O(a)|w|^2$. Thus $w$ is bounded, and horizontality gives
\[
 b\,j_{T,s}(p,E_T)=-j_{T,s}(w,E_T)-\sum_j j_s(v_j,E_j).
\]
The right side is bounded and the coefficient of $b$ tends to $h>0$. Thus $b$ is bounded as well.

Write $A=A^p+L$ in the chart. Since $sL=D-D_x$, the tensor $L$ is smooth and sends tangent pairs on each incident mirror to tangent vectors there, as the mirror is linear in both coordinates. Temporarily replace the tangent metric by the Euclidean metric. In this product $v$ is bounded, so $L(v,v)$ is bounded by the product argument of Lemma 5. Pairing with $E_s$ in the actual metric is bounded by the covector estimate above. For $A^p$, Proposition~\ref{result:3} on the smaller factors bounds the pairing by $\sum_j\lambda_j\|v_j\|_s^2/(1-\sigma_j)$ using the scaled block norms. A finite cover completes the proof.
\end{proof}

\parthead{Conclusion of Theorem~\ref{B}}
Proposition~\ref{result:7} gives the flow for all $s<1$, so \eqref{eq:1} holds globally. For a transported nonzero horizontal vector, Proposition~\ref{result:9} bounds the absolute value of the right side of \eqref{eq:13} by a uniform constant on some $[s_0,1)$. Integrating from $s_0$ to $s$ bounds the ratio
\[
 \frac{Q_s(v_0,v_0)/a_s}{Q_{s_0}(v_0,v_0)/a_{s_0}}
\]
above and below by positive constants independent of the initial point and vector. Using \eqref{eq:1} on $[0,s_0]$ proves \eqref{eq:2}.\hfill$\square$

\end{document}